\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,tikz}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headsep=16pt]{geometry}
\usepackage{microtype}
\definecolor{sea}{RGB}{14,76,86}
\definecolor{rust}{RGB}{153,61,27}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Hausdorff dimension of the spectrum and concentration of the density of states for the planar squiral Hamiltonian}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\Hd}{\dim_{\rm H}}
\newcommand{\Sig}{\Sigma_\lambda}
\newcommand{\nuL}{\nu_\lambda}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\JJ}{\mathcal J}
\newcommand{\BB}{\mathcal B}

\newcommand{\WW}{\mathcal W}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\spc}{\operatorname{spec}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ee}{\mathrm e}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[The spectrum of the planar squiral Hamiltonian]{Hausdorff dimension of the spectrum and concentration of the density of states for the planar squiral Hamiltonian}
\author{Yiran Lv}
\hypersetup{pdfauthor={Yiran Lv}}
\thanks{Research preprint. OpenAI Codex assisted with the derivations, writing and verification code. The proofs await independent verification.}
\date{}
\subjclass[2020]{Primary 47B36, 81Q10, Secondary 28A78, 37C45}
\keywords{Discrete Schr\"odinger operator, squiral substitution, spectral decimation,
Hausdorff dimension, density of states}
\begin{document}
\begin{abstract}
We study the nearest-neighbour Schr\"odinger operator on the square lattice
with the binary squiral potential. At every sufficiently large fixed coupling
the spectrum has Hausdorff dimension at least that of the real repeller of
$z(z-3)(z-5)$, approximately $0.49195457$. The density of states has
R\'enyi dimension zero at every order greater than one. Nevertheless, the
set of energies at which its local dimension equals one has Hausdorff
dimension at least $0.49019$. We obtain these conclusions in the same
fixed energy window for positive coupling. The proof combines decay
measured by visits to the high-potential sites with a reduction of the
boundary Green matrices to one resonant direction per interface.
Exact counts in nested energy intervals then relate the density of states
to the expansion rates of the cubic.
\end{abstract}
\maketitle
\section{Introduction}

For a two-colour substitution on $\Z^2$ we construct a positive-dimensional
subset of the spectrum and, in the same energy window, spectral islands
whose masses decay more slowly than any power of their widths.
One such island at each scale suffices to force vanishing R\'enyi
dimensions of order greater than one. We also show that an individual
island in our construction can account for a vanishing fraction of the
corresponding moment. Both conclusions follow by making different choices
at the end of the same sequence of Schur complements.

Write $0$ for black and $1$ for white. The substitution $\mathcal S$
acts on a symbol $b$ by
\[
 \mathcal S(b)=
 \begin{pmatrix}
  1-b&b&1-b\\ b&b&b\\1-b&b&1-b
 \end{pmatrix}.
\]
Let $\Omega$ consist of all colourings of $\Z^2$ whose finite patterns
occur in iterated substituted squares. For $v\in\Omega$ we consider
\begin{equation}\label{op}
 (H_{\lambda,v}u)(x)=\sum_{|y-x|_1=1}u(y)+\lambda v(x)u(x),
 \qquad u\in\ell^2(\Z^2).
\end{equation}
We denote the common spectrum by $\Sig$ and the density of states
probability measure by $\nuL$. The normalization is per lattice site.
Section~\ref{sec:geom} gives the elementary hull and frequency facts we use.
For weights $2v-1$ and coupling $h$, the spectrum is
$\Sigma_{2h}-h$.

Let $D=[0,28/5]$ and let $K_p$ be the set of points whose entire forward
orbit under $p$ stays in $D$, where
\[
 p(z)=z(z-3)(z-5),\qquad d_p=\Hd K_p,\qquad
 J_*=[2.24674535,\,2.24675197].
\]
All terminating decimals specifying intervals or inequalities are exact.

\begin{theorem}\label{main}
There exists $\Lambda<\infty$ such that for every $\lambda>\Lambda$,
\begin{equation}\label{mainlb}
                 \Hd(\Sig\cap J_*)\ge d_p.
\end{equation}
For this same coupling, there are constants $c,C>0$ and compact portions
$B_n$ of the spectrum in $J_*$, bounded on both sides by gaps, for
every sufficiently large integer $n$, with
\begin{equation}\label{island}
    \nuL(B_n)=\frac{1}{54\cdot9^n},\qquad
    \diam B_n\le C\exp[-c(3/2)^n].
\end{equation}
Consequently, for every $t>1$,
\begin{equation}\label{renyi}
  \lim_{\epsilon\downarrow0}
  \frac{\log\sum_{j\in\Z}\nuL([j\epsilon,(j+1)\epsilon))^t}
       {(t-1)\log\epsilon}=0 .
\end{equation}
\end{theorem}

For a probability $\nu$ write $d_\nu(E)$ for
$\lim_{r\downarrow0}\log\nu([E-r,E+r])/\log r$ when the limit exists.
Put $\mathcal E_\lambda(d)=\{E\in\Sig\cap J_*:d_{\nuL}(E)=d\}$.

\begin{theorem}\label{multi}
For the same $\Lambda$ and every $\lambda>\Lambda$,
\[
          \Hd\mathcal E_\lambda(1)\ \ge\ 0.49019 .
\]
There are two exponents
\[
 d_{\rm h}=\frac{\log9}{\log(5+8\sqrt2)},\qquad
 1.1208268<d_{\rm b}<1.1208269
\]
realized in $J_*$. For every $d_{\rm h}<d<d_{\rm b}$ the set
$\mathcal E_\lambda(d)$ has positive Hausdorff dimension.
\end{theorem}

The unitary $u(x)\mapsto(-1)^{x_1+x_2}u(x)$ conjugates $H_{-\lambda,v}$
to $-H_{\lambda,v}$. Both theorems therefore apply also to negative
couplings of sufficiently large magnitude, in the reflected window.
We give no numerical bound for $\Lambda$. The estimates concern a subset
of the spectrum and leave open the dimension of the full spectrum.

\subsection{Relation to earlier work}
Baake and Grimm~\cite{BG} describe the squiral through a bijective block
substitution and determine the diffraction of its balanced weights.
Here the energy variable belongs to the operator~\eqref{op}. Its potential
cannot be written as a sum of a function of $x_1$ and a function of $x_2$,
since a legal checkerboard has nonzero mixed difference.
For comparison, Damanik and Gorodetski~\cite{DG} use arithmetic sums of
Cantor sets to separate properties of the spectrum and the density of
states in the square Fibonacci model. The one-dimensional Fibonacci
Hamiltonian provides a setting in which an expanding dynamical system
controls several spectral dimensions~\cite{DGY}.

Band, Beckus, Pogorzelski and Tenenbaum~\cite{BBPT} give criteria for
spectral approximation in the Hausdorff metric for substitution systems.
Such convergence by itself gives no lower bound on Hausdorff dimension.
Here we control the separation and masses of a selected family of
spectral pieces at arbitrarily small scales.

The polynomial in~\eqref{mainlb} is familiar from Vicsek spectral
decimation, for which we refer to Zhou~\cite{Z} and Pollicott and
Slipantschuk~\cite{PS}. Under $z=-6y$ it is conjugate to
$y\mapsto y(6y+3)(6y+5)$. The three inverse branches on $[0,6]$
already have images in $D$ (use $p(28/5)>6$ on the last branch).
Thus the invariant compact set agrees, after rescaling, with the set in
\cite[Theorem 3]{PS}. In particular $d_p=0.49195457005266\ldots$ to the
precision reported there. Our use of this result is confined to
identifying the numerical value of $d_p$. The estimates transferring
the repeller to~\eqref{op} are proved below.

\subsection{Structure of the proof}
At infinite coupling, the black components have a particularly simple
growth rule. At finite coupling every white site is still available to a
path. The minimum number of white visits between distinct components surviving
$n$ substitutions grows at least as $(3/2)^n$. This allows us to remove
the younger components and to replace the remaining operator by copies of a
single matrix and corrections supported near pairs of facing tips
(Sections~\ref{sec:geom} and~\ref{sec:local}).

The number of variables at a tip grows with $n$. We retain all of them.
One combination on each joined pair is close to resonance. A cross has
four such pairs, and rescaling their four-dimensional matrix gives the
cubic and two transverse multipliers (Section~\ref{sec:boundary}).
We select return words that contract both transverse directions
(Section~\ref{sec:dyn}). A preliminary iteration on the high branch lets
us use each finite collection of these words at the same fixed coupling
(Section~\ref{sec:persist}).

A complete return interval at scale $n$ carries exactly
$1/(162\cdot9^n)$ of the density of states. Ending instead near an isolated
two-site level gives~\eqref{island}. These counts prove spectral inclusion
and determine the local exponents (Sections~\ref{sec:counts}
and~\ref{sec:dim}). Appendix~\ref{sec:check} specifies the finite rational
checks used in the proof. The supplement \texttt{verify.py} implements
them using the Python standard library.
\section{The black graph and the cost of a path}\label{sec:geom}

\subsection{Hierarchies and frequencies}
A marked configuration records, at every level $n$, a partition into
$3^n$-squares on a single coset of $3^n\Z^2$ and the colours of their
parents. We take compatible hierarchies obtained as local limits of
translated substituted squares with their canonical partitions, with
the distance to the outside boundary tending to infinity. Every element
of $\Omega$ admits such a hierarchy by taking occurrences of successively
larger neighbourhoods of the origin and passing to a diagonal subsequence.
In particular the parent colours at any fixed level form a legal colouring.
The marked space is compact and translation invariant. We may average
over any translation-invariant probability on it, obtained for example by
averaging translates and taking a weak limit.

Here are details ensuring that the quantities used below do not depend on
this choice. Each legal patch occurs in a supertile of some order, and
therefore in both supertiles of the next order. This gives bounded gaps
between its occurrences. Finitely supported approximate eigenvectors can
then be copied into every other configuration, giving a common spectrum.
For a fixed patch, its two frequencies counted wholly inside the order-$n$
squares evolve by
\[
 f_{n+1}=\frac19\begin{pmatrix}5&4\\4&5\end{pmatrix} f_n+O(3^{-n}).
\]
The error comes from the inner seams. The average converges and the
difference tends to zero. Tiling a large test square by order-$n$ squares
proves uniform frequencies. The same argument applies to the coarse
colouring at every fixed level. In particular both colours have frequency
$1/2$. The measure defined by
\[
   \int f\,d\nuL=\mathbb E\ip{\delta_0}{f(H_{\lambda,v})\delta_0}
\]
for continuous $f$ is independent of the marked law by polynomial
approximation. Its support is $\Sig$. Indeed if an open interval has
zero measure, its spectral projection almost surely kills every lattice
basis vector, by positivity and stationarity. The common spectrum then
misses that interval.

\subsection{Components at birth}
Let $\Phi G$ replace each vertex of a nearest-neighbour black graph $G$
by a five-vertex cross at three times its position and join the facing
tips across each old edge. The black graph after a substitution consists
of the inflated old black components and new components around corners of
parent squares. A new black vertex is a corner of a white parent. Its two
inward neighbours are white, and its only possible black neighbours are
corners at the same junction. No monochromatic $2$ by $2$ patch occurs.
Indeed, inside a single substituted tile one sees a three-to-one pattern,
across one seam each of the two sides sees both colours, and across two
seams the patch is the complement of the parent patch. Induction proves
the assertion. Each new component thus has one of three shapes $P_1,P_2,P_3$,
respectively a point, an edge and a bent path on three vertices.
Figure~\ref{fig:cores} illustrates three successive inflations of $P_1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.2mm,y=4.2mm,line join=round]
\begin{scope}[scale=2.1]
\foreach \x/\y in {0/0,1/0,-1/0,0/1,0/-1}{
  \fill[sea!12] (\x-.5,\y-.5) rectangle (\x+.5,\y+.5);
  \fill[sea] (\x,\y) circle (2pt);
}
\foreach \k in {-1.5,-.5,.5,1.5}{
  \draw[gray!65,thin] (\k,-1.5)--(\k,1.5) (-1.5,\k)--(1.5,\k);
}
\draw[sea,thick] (-1,0)--(1,0) (0,-1)--(0,1);
\end{scope}
\node at (0,-5.45) {\small $\Phi P_1$};
\begin{scope}[shift={(8.5,0)}]
\foreach \x/\y in {0/0,3/0,-3/0,0/3,0/-3}{
  \draw[gray!65,dashed] (\x-1.5,\y-1.5) rectangle (\x+1.5,\y+1.5);
  \draw[sea,thick] (\x-1,\y)--(\x+1,\y) (\x,\y-1)--(\x,\y+1);
  \foreach \a/\b in {0/0,1/0,-1/0,0/1,0/-1}
    \fill[sea] (\x+\a,\y+\b) circle (1.6pt);
}
\foreach \t in {0,90,180,270}{
  \draw[rust,line width=1.7pt] (\t:1)--(\t:2);
  \draw[rust,thick] (\t:4) circle (3pt);
}
\node at (0,-5.45) {\small $\Phi^2P_1$};
\end{scope}
\begin{scope}[shift={(19.5,0)}]
\foreach \x/\y in {0/0,3/0,-3/0,0/3,0/-3}{
  \foreach \i/\j in {0/0,1/0,-1/0,0/1,0/-1}{
    \pgfmathsetmacro{\u}{\x+\i}
    \pgfmathsetmacro{\w}{\y+\j}
    \draw[sea,line width=.7pt] (\u-.333,\w)--(\u+.333,\w)
                                (\u,\w-.333)--(\u,\w+.333);
  }
  \draw[sea,line width=.7pt] (\x-1,\y)--(\x+1,\y) (\x,\y-1)--(\x,\y+1);
}
\foreach \t in {0,90,180,270}{
  \draw[rust,line width=1.4pt] (\t:1.333)--(\t:1.667);
  \draw[rust,thick] (\t:4.333) circle (2pt);
}
\node at (0,-5.45) {\small $\Phi^3P_1$};
\end{scope}
\end{tikzpicture}
\caption{Successive black cores at different scales. In the last two
panels the four heavy links join the five constituent cores. Circles
mark the four tips retained at the next step. White sites and younger
black components are suppressed.}\label{fig:cores}
\end{figure}

For use in the counting argument, the frequency of $P_2$ births per
site is $1/54$. To see this, let $a$ be the frequency of equal neighbours
in a specified coordinate direction. Among internal bonds of a substituted
tile this fraction is $1/3$, while across tile boundaries it is $a$.
Thus $a=2/9+a/3=1/3$. A striped square consists of one black and
one white row, or one black and one white column.
Its frequency $b$ satisfies $9b=4a+b$, by the single-seam and
double-seam cases above. Thus $b=1/6$. Each striped parent square creates
one black dimer per junction, giving $b/9$. Checkerboards and three-to-one
patches of both colourings occur (one may also read them in a second
iterate), so all three birth types occur.

Write $S_n$ for the union of the retained black cores after tracing back
$n$ generations, $X_n=\Z^2\setminus S_n$, and $Y_n=S_n\setminus S_{n+1}$.
In particular $X_0$ is the white set. Components of $Y_n$ are the
$\Phi^nP_i$ and have \emph{age} $n$. We allow infinite ancestry.
Since $S_n$ has frequency $(5/9)^n/2$, the probability that any site
in the plane has infinite ancestry is zero by countable subadditivity.
All norm estimates below hold also on the exceptional configurations.

\subsection{A distance adapted to the potential}
Give a lattice edge $xy$ length $(v(x)+v(y))/2$. The induced
pseudodistance counts white visits between black endpoints. For a subset
of the lattice use the intrinsic distance, allowing infinite distances.

\begin{lemma}\label{cost}
Put $a_0=3/2$ and $h_n=(4/5)a_0^n$. Distinct components of $S_n$ are
at distance at least $h_n$. A path starting at a specified point of $S_n$
and immediately entering $X_n$ has $\ell^1$ displacement at most
$5\cdot2^{n-1}k$ up to its first return to $S_n$, where $k$ counts white
visits along the path. The same displacement bound holds if the path stops
inside $X_n$.
\end{lemma}
\begin{proof}
An $m$-fold descendant of a vertex lies in the $\ell^1$ ball of radius
$(3^m-1)/2$ about its rescaled centre. Distinct components of $S_m$ are
at ordinary distance at least $3^m+1$, and a component of age $l$ has
diameter at most $3^{l+1}-1$.

For the separation claim take a segment between consecutive distinct
deep components with no intervening visit to $S_n$. We remove repeated
visits to an intervening shallow component by connecting the first
and last visits inside it. We keep the prescribed endpoints unchanged,
even for excursions returning to their starting component below.
Write $u_l$ for the number of intervening age-$l$ components
and set $x_m=1+\sum_{l=m}^{n-1}u_l$. Then $x_0\le k$. Cutting the path
at visits to components of age at least $m$ produces $x_m$ intervening
passages. The number of edges incident to white sites is at most $2k$,
so
\[
 (3^m+1)x_m\le 2k+3\sum_{l=0}^{m-1}3^l u_l .
\]
Using $u_l=x_l-x_{l+1}$ and moving the final term to the left gives,
for $t_m=3^{m-1}x_m$, $m\ge1$,
\[
 t_m\le 5k/6+\sum_{j=1}^{m-1}t_j.
\]
Hence $x_m\le(5/4)k(2/3)^m$. Apply this at $m=n$.
For the displacement claim omit the final deep component from the count,
putting $x_m=\sum_{l=m}^{n-1}u_l$. The same inequalities hold by counting
only completed passages to shallow components of age at least $m$.
Since the path leaves its given first point immediately, its displacement
is bounded by $2k+3\sum_{l<n}3^lu_l\le 5k+6\sum_{1\le m<n}t_m
\le5\cdot2^{n-1}k$ for $n\ge1$. The case $n=0$ follows from the white
edges alone.
\end{proof}
\section{Elimination and comparison of cells}\label{sec:local}

We use the sign $E-H$ throughout. Let $F_n$ be its Schur complement on
$S_n$ after eliminating $X_n$ and let $G_n=(E-H_{X_n})^{-1}$, where
a subscript on $H$ denotes compression. For each $j$ put
\[
    b_j=\exp(K(j+1)^2),\qquad K\ge 4.
\]
All bounds in this section are for $|E|\le 5$. We assume through stage
$n-1$ that for all marked configurations and every component $C$ of $Y_j$,
\begin{equation}\label{test}
        \norm{(F_j|_C)^{-1}}\le b_j,\qquad 0\le j<n .
\end{equation}
The inverses refer to compressions of the current Schur complement.
Hypothesis~\eqref{test} is imposed at the energy under consideration.
We will verify it on successively smaller intervals. No inverse is
assumed on the discarded parts of those intervals.

\begin{lemma}\label{weight}
For $\lambda$ sufficiently large as a function of $K$, assumption
\eqref{test} gives an inverse on $X_n$. Its conjugates by multiplication
by $\ee^f$ have norm at most $C b_n$ whenever $f$ is bounded and
Lipschitz with constant $\gamma=(\log\lambda)/12$ for the intrinsic
white distance on $X_n$. The part of $F_n$ between distinct components
of $S_n$ has operator norm at most $C\exp(-\gamma h_n)$.
\end{lemma}

\begin{proof}
Write $\norm{B}_s=\sup_f\norm{\ee^f B\ee^{-f}}$ for the indicated
weighted norm with constant $s$, initially on the full lattice, using
restrictions for rectangular matrices. These norms are submultiplicative
and unchanged by adjoints. If sets $U,V$ are at distance at least $h$,
adding $\delta\min(h,d(\cdot,V))$ to a test function gives
\begin{equation}\label{separate}
   \norm{\one_U B\one_V}_{s-\delta}\le
         \ee^{-\delta h}\norm B_s,\qquad 0\le\delta\le s .
\end{equation}
For a matrix on a union of mutually separated components its
off-diagonal part satisfies the same inequality with factor four.
Assign the components independently to $U$ or $V$ with equal
probabilities. Four times the weak expectation of $\one_U B\one_V$
equals the off-diagonal part. This bounds the entire operator uniformly
in the number and sizes of the components.

Start with $s_0=(\log\lambda)/3$. The weighted norm of the white adjacency
is at most $4\ee^{s_0}$ and that of the black-to-white incidence at most
$4\ee^{s_0/2}$, by row and column sums. A Neumann series gives
$\norm{G_0}_{s_0}\le2/\lambda$, $\norm{F_0}_{s_0}\le10$ for large
$\lambda$. Decrease $s_j$ to $s_{j+1}=s_j-\delta_j$, with
\[
       \delta_j=\frac{4\log b_j+\log 8192}{h_j}.
\]
Explicitly $\sum_{j\ge0}\delta_j=(5/4)(180K+3\log8192)$, so the
condition $s_j\ge 2\gamma$ follows from $\log\lambda\ge6\sum_j\delta_j$.
This large bound accounts only for the loss of weight in this step.
Assuming $\norm{F_j}_{s_j}\le12$, the off-component part in norm
$s_{j+1}$ is at most $\kappa_j=b_j^{-4}/100$ by Lemma~\ref{cost}
and~\eqref{separate}. The direct sum of the diagonal inverses on $Y_j$
has weighted norm at most $b_j$, because every admissible $f$ is constant
on a black component. Thus the entire $Y_j$ block has inverse of weighted
norm at most $2b_j$. Its elimination changes the compression to
$S_{j+1}$ by at most $2b_j\kappa_j^2$ in this norm. The sum of these
bounds is less than one, closing the induction. Spending $\gamma$ once
more at level $n$ proves the last assertion.

For the intrinsic estimate, perform exactly the first $n$ eliminations
on $X_n$ alone. At each earlier stage the new Schur complement is the
compression of the old one to $S_j\setminus S_n$, since all omitted
coordinates were still active. The same unweighted inverse tests hold.
Restricting paths can enlarge the class of admissible weights. Start
the weighted induction afresh on $X_n$ with the same white row and
column bounds. Every earlier black component in $X_n$ remains connected
by zero-length paths, and the lower bounds $h_j$ on the distances between
these components still hold. Thus the same losses and off-component
estimates apply at each of the $n$ steps. The unit triangular factors of the block
factorization and their inverses have norms at most $1+2b_j\kappa_j$
at stage $j$, and at most $1+8\lambda^{-5/6}$ at the white elimination.
Their product is bounded. Multiplication by the inverse diagonal blocks
between the two triangular products proves the bound for $G_n$.
\end{proof}

\subsection{Local dependence}
The self-energy in $F_n$ is $-T_nG_nT_n^*$, with $T_n$ the adjacency
from $X_n$ to $S_n$. Its entries at ordinary distance $R$ obey
\begin{equation}\label{entry}
 C b_n^2\exp\left[-c\gamma\left(R/2^n-C_0\right)_+\right].
\end{equation}
Here and below, saying that an entry obeys a bound refers to its modulus.
The same bound holds for the difference of entries near the centre of
two identical marked patches of radius $R$, provided both endpoints
are within the middle half of the patches. Only the colours and the
membership in $S_n$ have to agree.

Indeed $T_n$ only reaches white sites. Connect the two white neighbours
through $X_n$, appending the initial and final edges. Lemma~\ref{cost}
bounds the intrinsic distance below by $cR/2^n-C_0$, allowing for the
two half-endpoints. This proves the first assertion. For the second,
identify the common interior by a partial identity $V$ cut off one step
inside its boundary. In
\[
 G_n V-V\widetilde G_n
   =G_n(H_{X_n}V-V\widetilde H_{\widetilde X_n})\widetilde G_n
\]
the middle factor has bounded norm and is supported at the cut. Apply
the same path bound from the interior to that cut. Differentiating these
estimates in the physical energy costs at most another $C b_n^2$,
since $\partial_E G_n=-G_n^2$ has the corresponding weighted bound.
All derivative statements use the same choice of geometric patches.

If~\eqref{test} holds also for $j=n$, the change
$F_{n+1}-F_n|_{S_{n+1}}$ and its derivative are bounded by
$C b_n^{C}\exp(-c\gamma h_n)$. For the value, use the off-component
bound twice in the Schur formula. For the derivative use
$F_n'=I+T_n G_n^2 T_n^*$ and differentiate the inverse of the $Y_n$
block. At least one of the two connecting factors still carries the
off-component bound.

\subsection{A single cell and a single interface}
Write $C_n=\Phi^n P_1$ for the core in one black order-$n$ square.
A terminal is the portion of this core in an $\ell^\infty$ ball of
radius $3^n/20$ about one of its four extreme tips.
For all sufficiently large $n$ these terminals are disjoint.
In a larger cross the exterior terminal of each satellite is contained
in the corresponding new terminal. An assembly $\mathcal A_n(G)$ on
a coarse black graph $G$ places a copy of $U_n$ on each core and
subtracts a copy of a self-adjoint matrix $W_n$ on the two facing
terminals at every edge. The pair matrix may have diagonal blocks.
All copies are made using the rigid symmetries of the lattice.

\begin{proposition}\label{template}
There is an absolute $n_{\rm g}$ such that, under~\eqref{test},
for $n\ge n_{\rm g}$ one can choose $U_n,W_n$ with square and
edge symmetries, respectively, for which on the graph $G$ of all
level-$n$ black parents
\begin{equation}\label{eta}
 \norm{F_n-\mathcal A_n(G)}_{C^1}
 \le \eta_n,\qquad
 \eta_n=C\exp\{C K(n+1)^2-c(\log\lambda)(3/2)^n\}.
\end{equation}
The norm here is the sum of the operator norm and that of the physical
energy derivative. If the test holds also for $j=n$, then
\begin{align}
 U_{n+1}&=\mathcal A_n(\Phi P_1)+D_n,\nonumber\\
 W_{n+1}&=\iota_n W_n\iota_n^*+D_n^{\,e},\qquad
 \norm{D_n}_{C^1}+\norm{D_n^{\,e}}_{C^1}\le C\eta_n .\label{update}
\end{align}
Here $\iota_n$ embeds the terminal pair of the two facing satellites.
The constants are uniform after increasing the lower bound on $\lambda$
depending on $K$.
\end{proposition}
\begin{proof}
Fix once and for all a legal realization of a single $P_1$ and of an
isolated $P_2$ at each parent scale. Compress $F_n$ to the corresponding
one or two cores. Average the first matrix over square symmetries to
define $U_n$. Subtract the averaged pair matrix from $U_n\oplus U_n$
and compress the difference to the two facing terminals to define $W_n$.
Use the pair stabilizer for the second average.

Here are the estimates justifying this prescription. Put
$R=\lfloor 10^{-4}3^n\rfloor$. A site of $C_n$ within $s$ of one
side is within $\ell^1$ distance $2s$ of that tip, by the diamond
bound in Lemma~\ref{cost}. Hence the radius-$4R$ ball at a retained site
meets at most one other parent square. Whenever it does, that site and
any retained site within $R$ of it belong to the prescribed terminal
region or the facing one. In a neighbouring white square the retained
set is empty. In a black one it is exactly the neighbouring core.
Consequently every pair of retained sites at distance at most $R$ has
a matching patch in the single or pair sample. If a pair of sites in
one terminal sees no change of environment, the diagonal correction
from the pair sample is itself within the comparison error of zero.
Averaging preserves these estimates because all rigidly transformed
samples give the same required patches.

For the discarded entries at distance larger than $R$, apply
\eqref{entry} and sum absolute values along rows and columns.
There are at most $4l$ sites at distance $l$. The exponential tail costs
at most a factor $C9^{Cn}$ after decreasing its exponent by a fixed
factor, once $R/2^n>2C_0$. The local differences are summed over
$O(R^2)$ sites. The same estimates apply to the derivative. This proves
\eqref{eta}, with $n_{\rm g}$ chosen to meet these geometric requirements.
It also proves the comparison for restrictions of arbitrary components.

In a single next-generation sample, the five old cores are joined by
exactly four old edges. In a pair sample, one additional edge joins the
exterior satellites. Compare each with the compression before eliminating
$Y_n$ using the estimate following~\eqref{entry}. The two comparisons
give~\eqref{update}, since the old outside pair is supported inside the
new terminal pair. All approximations are in operator norm.
\end{proof}

For each fixed $K$, the sequence in~\eqref{eta} can be made smaller
than $\exp[-M(n+1)^2]$ for all $n\ge n_{\rm g}$, for any prescribed
$M$, by increasing $\lambda$. At a fixed sufficiently large $\lambda$
it eventually beats the same bound for every $M$. We use these two
statements in this order.
\section{Boundary matrices and the cubic}\label{sec:boundary}

\subsection{Encoding a changing interface}
On a core let $\Gamma_i$ observe terminal $i$ in a real Hilbert space
of boundary coordinates. Collect the four observations in $\Gamma$.
Use frames related by quarter turns and identify the two frames of a
facing pair by a half turn. We represent its interaction as
\begin{equation}\label{connector}
 W_n=\Gamma_{\rm pair}^*\,\JJ\,\Gamma_{\rm pair},\qquad
 \Gamma_{\rm pair}=\diag(\Gamma_i,\Gamma_{i+2}),\qquad
 \JJ=\JJ^*=\JJ^{-1}.
\end{equation}
In the decoupled white-site limit each observation evaluates the tip
and $\JJ$ exchanges the two coordinates. The following device permits
the other sites in a terminal to participate.

If a new pair interaction $D$ has $C^1$ norm bounded by a constant
$\varepsilon<1/4$, add on each side the observation
$(\varepsilon^{1/4}P,0)$, where $P$ is restriction to that terminal.
On both sides together, grouping the zero observations last, add
\begin{equation}\label{dilation}
  B=D/\sqrt{\varepsilon},\qquad
  \JJ(B)=
  \begin{pmatrix}
     B&(I-B^2)^{1/2}\\ (I-B^2)^{1/2}&-B
  \end{pmatrix}.
\end{equation}
This involution represents exactly $D$. Its $C^1$ distance to the
exchange $\JJ(0)$ of used and unused copies is $O(\sqrt{\varepsilon})$
by the power series. The number $\varepsilon$ is fixed on the whole
energy interval, so $\Gamma$ is independent of energy. All symmetries
of $D$ are respected. Copy old observations on the exterior satellites,
and apply~\eqref{dilation} to $D_n^{\,e}$ in~\eqref{update}. The sum of
the squared norms of the added observations is bounded by
$C\sum_n\eta_n^{1/2}$, apart from an initial correction.
Thus $\norm\Gamma$ stays bounded even when different coordinates use
the same physical site. Comparisons between generations use zero padding
of observations and padding by $\JJ(0)$ for the involutions. One may
equivalently work in a common countable direct sum. Inertia computations
will always use only the finitely many coordinates introduced so far.

\subsection{Gluing formula}
When $U=U_n$ is invertible set
\[
       R=U^{-1},\qquad P=R\Gamma^*,\qquad L=-\Gamma R\Gamma^*.
\]
On a collection of copies, use $\oplus$ to denote direct sums. Write
$I$ for the incidences of joined edges and $O$ for any exterior ports
we wish to observe. Thus $L_{IO}$ is a submatrix of $L_\oplus$ and
$P_I$ consists of selected columns of $P_\oplus$. Put
$M_I=\JJ_I+L_{II}$, where $\JJ_I$ is the sum of pair involutions.
The two Schur complements of
\begin{equation}\label{block}
        \begin{pmatrix}U_\oplus&\Gamma_I^*\\\Gamma_I&\JJ_I\end{pmatrix}
\end{equation}
are $M_I$ and the assembled physical matrix.
Consequently the inverse $R^\circ$ and its exterior observations are
given by
\begin{align}
 R^\circ &= R_\oplus+P_I M_I^{-1} P_I^*,\nonumber\\
 P_O^\circ &= P_O-P_I M_I^{-1}L_{IO},\qquad
 L^\circ=L_{OO}-L_{OI}M_I^{-1}L_{IO}.                 \label{glue}
\end{align}
For the five-cell cross, $I$ consists of eight incidences and $O$ of
the four outward tips of the satellites. The two lateral ports of each
satellite are unused. This is the update before the errors
in~\eqref{update}.

\subsection{One resonant direction per edge}
By symmetry the diagonal block of $L$ is $C$, the cyclically next block
is $X$ and the opposite block is $Y$. The preceding block is $X^*$.
The opposite block is symmetric. The reflection fixing a port conjugates
$X$ to $X^*$ and commutes with $C$ and $Y$. Pair exchange splits $\JJ$
into symmetric and antisymmetric involutions $J_+$ and $J_-$. In the
limiting configuration $C=-ee^*$, where $e$ is the original tip
coordinate, $J_+e=e$, $J_-e=-e$, and the extra coordinates carry idle
involutions. Hence $C+J_-$ is uniformly invertible and $C+J_+$ has
a simple eigenvalue zero with a gap of one from the remaining spectrum.
These gaps persist in a fixed small operator-norm neighbourhood. Let
$\mu$ be the continued small eigenvalue, $r$ its real unit eigenvector
with $\ip r e>0$. It is even under the port reflection. Its projection
and all derivatives used below have dimension-independent bounds, by
integrating the resolvent on a fixed circle about zero.

Set $x=\ip r{Xr}$, $y=\ip r{Yr}$ and introduce the scalars
\begin{equation}\label{coordinates}
 q=(x+y)/2,\quad \alpha=(y-x)/(x+y),\quad
 z=2(1+\alpha-\mu/q),\quad s=1+\alpha-z/2.
\end{equation}
Use these coordinates for $q y\ne0$. To extend the gluing formula
to $q=0$, write
\begin{align}
 V&=Yr/y,\qquad \bar C=C-qsrr^*,\nonumber\\
 X&=q\big((1-\alpha)VV^*+U_X\big),\qquad
 Y=q\big((1+\alpha)VV^*+U_Y\big).                         \label{shape}
\end{align}
Thus $\ip rV=1$, $(\bar C+J_+)r=0$, $U_Yr=0$ and
$\ip r{U_Xr}=0$. In these coordinates $r$ is recovered from $\bar C,J_+$.
We work near the tip state $\bar C=-ee^*$, $V=e$, $U_X=U_Y=0$
with $\JJ$ near its initial padded value. The identity
$\ip r{X^*r}=x$ suffices for turns in either direction.

\begin{lemma}\label{reduction}
On compact $z$-intervals avoiding $1,5$, and for small $q,\alpha$,
the cross update~\eqref{glue} extends analytically in the scaled variables.
On $q=\alpha=0$ its scalar map and transverse derivatives satisfy
\begin{equation}\label{face}
 z'=p(z),\qquad
 \left.\frac{q'}q\right|_{q=\alpha=0}
   =m(z)=\frac1{(1-z)(5-z)},\qquad
 \left.\partial_\alpha\alpha'\right|_{q=\alpha=0}
   =u(z)=\frac{5-z}{1-z}.
\end{equation}
The transverse derivative in $(q,\alpha)$ is lower triangular.
Uniformly on these neighbourhoods,
\[
 \bar C'=\bar C+O(q),\quad V'=V+O(q),\quad
 U_X'=O(q),\quad U_Y'=O(q).
\]
The connector is unchanged. All estimates admit bounded first and second
derivatives of their analytic coefficients, independently of the number
of boundary coordinates.
\end{lemma}

\begin{proof}
There is one vector $(r,r)/\sqrt2$ on each joined edge. The orthogonal
complement of their span in $M_I$ has bounded inverse for small $|q|$,
since it is a perturbation of size $O(|q|)$ of the direct sum of the
gapped blocks. Eliminating this complement leaves
\[
 q M+O(q^2),\qquad
 M=sI+\tfrac12(1-\alpha)A_{\rm cyc}+\tfrac12(1+\alpha)A_{\rm opp}.
\]
The two adjacency matrices join neighbouring and opposite directions,
respectively. Only the central cell contributes off the diagonal here.
The coupling from exterior tip $i$ to the $i$th remaining vector is
$q(1+\alpha)V/\sqrt2+O(q^2)$, since the other end in the satellite
is its opposite port. Direct corrections to the exterior diagonal are
$O(q^2)$. Hence
\begin{equation}\label{updateL}
 L^\circ_{ij}=\delta_{ij}C-
      \frac{q}{2}(1+\alpha)^2 (M^{-1})_{ij} VV^*+O(q^2).
\end{equation}
The eigenvalues of $2M$ on constant, alternating and the two remaining
coordinates are, respectively,
\[
       T=5+\alpha-z,\qquad A=1+5\alpha-z,\qquad B=1+\alpha-z .
\]
The diagonal, adjacent and opposite entries of $M^{-1}$ are
$(T^{-1}+A^{-1}+2B^{-1})/2$, $(T^{-1}-A^{-1})/2$
and $(T^{-1}+A^{-1}-2B^{-1})/2$. Since $r'=r+O(q)$, we get
\begin{align}
 q'/q&=(1+\alpha)^2/(TB)+O(q),\qquad
 \alpha'=\alpha T/A+O(q), \nonumber\\
 \mu'/q&=s-\tfrac14(1+\alpha)^2(T^{-1}+A^{-1}+2B^{-1})+O(q).
                                                      \label{scalar}
\end{align}
The last line follows by first-order perturbation of the simple
eigenvalue, using $\ip rV=1$. Substituting in~\eqref{coordinates}
at $\alpha=0$ gives $z'=z(z-3)(z-5)$ on the face.
The leading opposite block stays nonzero after division by $q$,
so the definition of $V'$ gives $V+O(q)$. Subtraction of the two
rank-one parts now proves the estimates for $U_X',U_Y'$.

For uniformity, the two inversions used here are the inversion on the
gapped complement and the inversion of $M+O(q)$. Both have uniformly
convergent Neumann expansions on a slightly smaller neighbourhood.
In taking the spectral projection one can fix the moving complement
by the near-identity isometry between projections at distance less than
one, obtained by polar decomposition of $P'P+(1-P')(1-P)$.
All vanishing numerators were divided by $q$ only after their first
factor $q$ had been extracted. The remaining scalar divisors stay
away from zero. For clarity, the constraints in~\eqref{shape} admit
local analytic retractions with uniform derivative bounds. Within
the linear symmetry class first restore the involution by sending a
nearby symmetric pair matrix $J$ to $J(J^2)^{-1/2}$. Take $J_+$ from
this restored matrix. Next replace
$\bar C$ by $\bar C-\xi rr^*$, where $\xi$ is the small eigenvalue
of $\bar C+J_+$ and $r$ its normalized eigenvector. Normalize $V$
by $\ip rV$, compress $U_Y$ on both sides by $I-rr^*$ and subtract
$\ip r{U_Xr}rr^*$ from $U_X$. Each operation fixes admissible data.
In this order the last three changes leave $r$ fixed, since neither
the restored involution nor $\bar C$ is changed again. This gives the same derivative
bounds along the constrained curves, uniformly under padding.
\end{proof}

\begin{lemma}\label{coarse}
For any simple coarse subgraph $G$ of the square lattice, let
$\BB_G$ be the unsigned vertex-edge incidence matrix. The same elimination
of the gapped complement in~\eqref{block} leaves on its edges
\begin{equation}\label{edgeform}
 q\left(\frac{\BB_G^*\BB_G-zI}{2}
             +O(|q|+|\alpha|)\right).
\end{equation}
The error in operator norm is uniform in $G$. If $z$ stays a fixed
positive distance from $\spc(\BB_G^*\BB_G)$, then
$\norm{M_I^{-1}}\le C/|q|$ and
$\norm{\mathcal A_n(G)^{-1}}\le\norm R+C\norm P^2/|q|$
for sufficiently small $|q|+|\alpha|$.
\end{lemma}
\begin{proof}
At an edge the scaled diagonal is $1+\alpha-z/2$. Two edges sharing
a vertex give $(1\pm\alpha)/2$ according to their relative direction.
All other first-order terms vanish. Each edge meets at most six others,
so the perturbation norm on the full incidence space is $O(|q|)$
before the complement is eliminated. Its Schur correction on the
resonant coordinates is $O(q^2)$. The inverse bounds follow by block
inversion and~\eqref{glue}.
\end{proof}
\section{Returning branches of the cubic}\label{sec:dyn}

Write $g_0,g_1,g_2$ for the low, middle and high inverse branches
on $D$. They take values in $[0,1/2]$, $[2,3]$, $[5,28/5]$,
respectively. On the images $|p'|>4$ by the endpoint test in
Appendix~\ref{sec:check}. Let $g_w=g_{w_1}\circ\cdots\circ g_{w_k}$
for a word of length $k$. We use
\[
 J=[5.30,5.53],\qquad g_2g_2(D)\Subset J
\]
where $\Subset$ denotes compact containment in the interior.
Products along the first $k$ forward iterates of $z$ will be written
$m_w(z),u_w(z)$ when $z\in g_w(J)$.
The factor $m$ has a pole at an endpoint of a branch. For returning
orbits the identity
\begin{equation}\label{tele}
 \prod_{i=0}^{k-1}|m(p^i z)|
   =\frac{|z|}{|p^kz|}
       \prod_{i=0}^{k-1}\left|\frac{p^iz-3}{p^iz-1}\right|
\end{equation}
removes that singularity. Use the positive functions on the branch images
\[
        f_j(z)=\max\{10^{-3},|(z-j)/(z-1)|\},\qquad j=3,5 .
\]
The maps $\log f_j$ and $\log |p'|$ are Lipschitz on each of the three
images. For two points of $g_w(D)$ their $i$th iterates have separation
at most $|D|4^{i-k}$ for $0\le i<k$. Thus sums of each of these
functions along the word have oscillation bounded independently of $w$.

\begin{lemma}\label{words}
For each $0.49\le s<d_p$ there is a finite family $\WW$ of words of a
common length $k$ such that $g_w(J)\Subset J$ are pairwise disjoint and
\begin{align}
 \sup_{g_w(J)}|m_w|<1/4,\qquad
 \sup_{g_w(J)}|u_w|<1/4,\qquad
 \sum_{w\in\WW}L_w^{-s}>1,\qquad
 L_w>\sup_{g_w(J)}|(p^k)'| .                              \label{wordconditions}
\end{align}
Each branch can be extended to cover a slightly larger interval than
$J$ with the same strict inequalities. On the finitely many intermediate
intervals before a return, the coordinates avoid $0,1,2,3,5$.
\end{lemma}

\begin{proof}
For $(j,t)=(3,30/100),(5,13/100)$ define the positive operator
\[
 (\mathcal L_{j,t}f)(y)=\sum_{i=0}^2
   |p'(g_i y)|^{-49/100} f_j(g_i y)^t f(g_i y).
\]
The finite estimates proved in Appendix~\ref{sec:check} give
\begin{equation}\label{press}
 \norm{\mathcal L_{3,30/100}^{64}\one}_\infty\le0.002091,\qquad
 \norm{\mathcal L_{5,13/100}^{64}\one}_\infty\le0.464915 .
\end{equation}
By positivity, iteration gives exponential decay for both operators
applied to $\one$. Increasing the derivative exponent from $0.49$ to
$s$ can only decrease each term.

Take all words starting with $22$. In either failure of the first two
tests in~\eqref{wordconditions}, the product of the corresponding $f_j$
at some point is bounded below by a positive constant by~\eqref{tele}.
The oscillation estimate gives a uniform positive lower bound at the
preimage of a fixed $y\in J$. Consequently the sum over failing words
of $(\sup_{g_w(J)}|(p^k)'|)^{-s}$ is exponentially small, by comparing
each summand with a term of $\mathcal L_{j,t}^k\one(y)$.
On the other hand the corresponding sum over all words starting with
$22$ tends to infinity. By bounded distortion the weights are comparable
to $|g_w(D)|^s$, and these intervals cover $g_2g_2(K_p)$, of dimension
$d_p>s$, with mesh tending to zero. Keep the successful words at a
sufficiently large fixed depth and enlarge their derivative bounds
slightly. The only points to exclude on intermediate branches either
reach zero and stay there, or leave $D$ since $p(1)=8$ and $p(2)=6$.
The endpoint after the word is in $J$, which excludes these alternatives.
Compactness and the strict tests allow the claimed extensions.
\end{proof}

\subsection{A curve obtained directly from physical energies}
We next establish access from $J_*$ to the coordinates of
Lemma~\ref{reduction}. In the limit $\lambda\to+\infty$ the white
coordinates decouple at bounded energies. At age one, the open cross
has four scalar tips. The negative Green matrix has constant diagonal
$C=-1/E+q$ and all off-diagonal entries
\[
          q=-\frac{1}{E(E^2-4)} .
\]
This follows by eliminating the centre of $E-A_{\Phi P_1}$.
Equality of the off-diagonal entries is preserved at every cross step
by permutation symmetry among the four satellites. In particular
$\alpha=0$. Set $a=1-z/2$, so $C=-1+qa$, and write
\[
       D_d=-(2a+d)+qa(a+d).
\]
In a central channel of eigenvalue $C+dq$ the internal
two-by-two matrix in~\eqref{glue} has diagonal $C+dq,C$ and
off-diagonal $1$, with determinant $qD_d$. For the star, $d=3,-1$.
The output eigenvalue in that channel is
$C-q(C+dq)/D_d$. Taking their difference and the repeated
eigenvalue gives the exact scalar update
\begin{equation}\label{hardstep}
   q'=\frac{q}{D_{-1}D_3},\qquad
   z'=-2\left(a-\frac{-1+q(a-1)}{D_{-1}}\right)D_{-1}D_3 .
\end{equation}
A dimer requires $d=0$, and a bent triple requires $d=\pm1$, by
diagonalizing at its central vertex. These are precisely the additional
determinants needed to exclude the earlier births.

\begin{lemma}\label{entrance}
In the black graph limit there exist, at arbitrarily high levels $n_0$,
closed intervals inside $J_*$ on which $z_{n_0}$ maps diffeomorphically
onto $J$. All earlier birth matrices and the current open matrix are
invertible there. The nonzero $q_{n_0}$ tends uniformly to zero together
with its derivative in $z_{n_0}$.
\end{lemma}
\begin{proof}
Births of age zero have adjacency norm at most $\sqrt2$. The age-one
cross has norm $2$. The checks in Appendix~\ref{sec:check} show that
four steps of~\eqref{hardstep} from age one on $J_*$ have all required
determinants nonzero and give a curve at age five crossing $J$ with
\[
 dz_5/dE>20000,\quad -0.003<q_5<0,\quad |dq_5/dz_5|<0.01 .
\]
In $[5.365,5.465]\Subset J$ a curve with $|q|\le0.003$ and
$|dq/dz|\le0.01$ crosses $J$ again under~\eqref{hardstep}, with
$dz'/dz>10$, $0<|q'/q|<0.8$ (using the continuous quotient at zero)
and $|dq'/dz'|<0.01$. All tests here have strict margins.
The slopes tend to zero because differentiation of $q'=qm_0(z,q)$,
where $m_0=(D_{-1}D_3)^{-1}$, gives the bound
$|dq'/dz'|\le0.08|dq/dz|+C|q|$.
Restrict to the full crossing after each iteration. This proves the
claim and also gives a slightly extended crossing at every fixed
entrance level.
\end{proof}
\section{Persistence at a fixed finite coupling}\label{sec:persist}

We now pass from the scalar model to~\eqref{op}. A \emph{return family}
will mean finitely many separated inverse branches of one common length
$k$, taking $J$ strictly inside $J$ with extensions and intermediate
avoidances as in Lemma~\ref{words}. We require both transverse products
to have norm less than one on each extended branch. We need no condition
on their individual factors. The single branch $g_2$ is an example,
by restriction to the high crossing in Lemma~\ref{entrance} at $q=0$.

\begin{proposition}\label{persist}
For a single finite $\Lambda$ and every fixed $\lambda>\Lambda$,
each return family can be implemented at a sufficiently late level $N$.
There is a closed physical interval in $J_*$ at level $N$ with coordinate
$z_N$ mapping it diffeomorphically onto $J$. Inside it are disjoint
closed subintervals for the selected letters, each mapping onto $J$
in coordinate $z_{N+k}$, and so on at every return. The following
properties hold.
\begin{enumerate}
\item On a full level-$n$ return interval, the tests~\eqref{test} hold
through $n-1$. The open matrix is invertible. With constants depending
on the family and $\lambda$, for some $B>1$,
\begin{equation}\label{growth}
  |q_n|^{-1}+\norm{P_n}+\norm{R_n}\le B^{n+1}.
\end{equation}
These bounds also hold during each retained word on the appropriate
restricted intervals.
\item At returns $q,\alpha$ and their slopes in $z$ tend to zero
uniformly with the number of returns. On each selected branch the map
$z_n\mapsto z_{n+k}$ approaches $p^k$ in $C^1$, uniformly in the
preceding choices. Its absolute derivative is bounded below by a fixed
number greater than one and can be bounded above by any prescribed
$L_w>\sup_{g_w(J)}|(p^k)'|$ after delaying the start. Distinct children
are separated in the parent coordinate by a uniform positive distance
and stay uniformly away from its endpoints.
\end{enumerate}
The starting level may be delayed to make $|q|+|\alpha|$ as small
as desired at all returns.
\end{proposition}

\begin{proof}
We give the curve estimates, the comparison of inverses, and the order in
which the constants are chosen.

\smallskip
\noindent\emph{Curves for the unperturbed gluing operation.}
Use $a=(q,\alpha)$, $b=(\bar C,V,\JJ)$ and $d=(U_X,U_Y)$ as
variables along a curve over $z$. In these paragraphs a subscript $z$
denotes differentiation along the curve. At $a=0$ a complete ideal word
acts as
\[
       (z,0,b,d)\ \longmapsto\ (p^k(z),0,b,0).
\]
The derivative in the two $a$-variables of its $a$-output is lower
triangular with diagonal $m_w,u_w$. This follows from~\eqref{scalar}
because $q'$ contains a factor $q$ and the map on $q=0$ is independent
of the other variables. The lower left entry is bounded uniformly over
our finite family and a fixed small ball of $b,d$. Use the norm
$M|q|+|\alpha|$ with $M$ large enough that these triangular matrices
have norm at most $\rho<1$. The ball for $b,d$ can be chosen once using
the gap of the unperturbed pair involution. A word may require a much
smaller neighbourhood in $a$, since an intermediate regular denominator
may be small.

Write $Z,A,B_0,D_0$ for the four outputs after a word. On slightly
extended word intervals the derivative of the axis map has modulus at
least $\ell>1$. Choose $1<\ell_0<\ell$ and $\rho<\rho_0<1$.
Uniform differentiability from Lemma~\ref{reduction}, applied a finite
number of times, gives
\begin{align}
 |A|&\le\rho_0 |a|,\qquad
 \norm{B_0-b}+\norm{D_0}\le C|q|, \label{position}\\
 |A_z|&\le\rho_0|a_z|+C|a|(1+\norm{b_z}+\norm{d_z}),\nonumber\\
 \norm{(B_0)_z}+\norm{(D_0)_z}
 &\le\norm{b_z}+C|a_z|+C|a|(1+\norm{b_z}+\norm{d_z}),\nonumber\\
 |Z_z-(p^k)'(z)|
 &\le C|a_z|+C|a|(1+\norm{b_z}+\norm{d_z}).                \label{slopes}
\end{align}
Indeed the $z,b,d$ derivatives of outputs vanishing identically on
$a=0$ are $O(|a|)$, and the increments in the second bound
of~\eqref{position} vanish already at $q=0$.
The same estimate for $Z-p^k$ without slopes follows by continuity.
These bounds also apply to intermediate steps with different constants,
without the transverse contraction. Their tangential derivatives stay
away from zero because $|p'|>4$ on the branch images.

Allow now a $C^1$ error of size $e_n$ at a word beginning at $n$,
measured in its incoming $z$ coordinate. Add $C e_n$ to the right
sides of the bounds. For sufficiently small incoming sizes and slopes
and sufficiently small $\sum e_n$, one has $|Z_z|\ge\ell_0$.
To see the invariance explicitly, bound $\norm{b_z}+\norm{d_z}$ first
by a fixed small number, then choose a much smaller upper bound for
$|a_z|$, and finally a smaller one for $|a|$ and the errors.
After division by $|Z_z|$, the coefficients of the old slope bounds
are at most $1/\ell_0$ and $\rho_0/\ell_0$, respectively.
The term $C|a_z|$ in the third inequality is absorbed by the first
choice of relative widths. The positions $a$ tend to zero with summable
norm by~\eqref{position}. Thus the total drift of $b$ can be made smaller
than any fixed remaining margin, and $d$ stays small. The slope inequalities
then give successively $a_z\to0$ and $b_z,d_z\to0$. Shrinking the input
widths also preserves any specified upper derivative margins. The endpoints
of the extended intervals still map past the two ends of $J$. Monotonicity
gives the required subintervals. These arguments use derivatives along
actual curves, without estimating any inverse map on all the shape
variables.

\smallskip
\noindent\emph{Order of the physical step.}
Suppose the tests hold through $n-1$ and the current reference state
is in a chosen one-step neighbourhood. For $P_1$ the birth inverse is
the open inverse. For $P_2,P_3$ the edge spectra in~\eqref{edgeform}
are $\{2\}$ and $\{1,3\}$. The selected neighbourhoods avoid these
numbers. Consequently every reference birth inverse has norm bounded by
\begin{equation}\label{birthbound}
             A_n=\norm{R_n}+C\norm{P_n}^2/|q_n|.
\end{equation}
If $2A_n\le b_n$ and $A_n\eta_n\le1/2$, Proposition~\ref{template}
and a Neumann series give the actual test at $n$ in every configuration.
Only now do we use~\eqref{update}.

For the star, the proof of Lemma~\ref{reduction} gives
$\norm{M_I^{-1}}\le C/|q_n|$, and
$\norm{L_{IO}}\le C|q_n|$ since exterior and joined observations
are on opposite ports of a satellite. Thus~\eqref{glue} gives
\begin{equation}\label{lifts}
 \norm{P_O^\circ}\le C\norm{P_n},\qquad
 \norm{R^\circ}\le \norm{R_n}+C\norm{P_n}^2/|q_n|.
\end{equation}
Estimating $P_n$ separately prevents the repeated squaring of the
full inverse bound.

We record explicitly how the physical corrections enter the curve
estimates. Suppose for the moment that the old inverse, lift and
$|q_n|^{-1}$ have fixed exponential bounds. The same is then true for
the right sides of~\eqref{lifts}. If $\norm{R^\circ}\norm{D_n}<1/2$,
the new open inverse has norm at most $2\norm{R^\circ}$ and differs
from $R^\circ$ by at most $2\norm{R^\circ}^2\norm{D_n}$. The new
observations in~\eqref{dilation} have norm $O(\eta_n^{1/4})$.
Use a common dilation budget $\varepsilon_n=C_e\eta_n$ at level $n$
on all branches, with $C_e$ chosen by~\eqref{update}. In particular
the embeddings and the old observations agree on shared prefixes.
The change in $P_O^\circ$ after padding, and the change in the
unscaled boundary matrix and connector, are bounded by
$C\exp(C(n+1))\eta_n^{1/4}$. For derivatives, the definition of $U_n$
and Lemma~\ref{weight} give $\norm{\partial_E U_n}\le 1+C b_n^2$.
The formula $\partial_E R=-R(\partial_E U)R$ and the product rule
give the same comparison, with prefactor $\exp[C_K(n+1)^2]$.
For instance the derivative of the inverse difference follows by
differentiating $-R_{n+1}D_n R^\circ$. The new connector derivative
is $O(\eta_n^{1/2})$ on its added coordinates.

On each of the finitely many one-step neighbourhoods the ideal
$|q'/q|$ is bounded below by a positive number by~\eqref{scalar}.
Here is the cost of extracting the scaled coordinates. Write $t=|q_n|$,
let $\mathfrak m^\circ=(C^\circ,X^\circ,Y^\circ,\JJ^\circ)$ be the
ideal output after padding and $\Delta$ its raw correction. The
ideal $|y^\circ|,|q^\circ|$ are at least $ct$, while
$\norm{X^\circ}+\norm{Y^\circ}+|\mu^\circ|\le Ct$.
These estimates persist on the segment to the corrected data when
$\norm\Delta\le c_1t$ for small $c_1$. The small eigenprojection
extends to that segment by the fixed gap. The extraction map $\Psi$
in~\eqref{coordinates}--\eqref{shape} then satisfies
$\norm{D^j\Psi}\le C t^{-j}$ for $j=1,2$. Indeed each quotient
has an $O(t)$ numerator and a denominator bounded below in modulus
by $ct$, with uniformly bounded raw derivatives.
Use $\bar C=C-\mu rr^*$ and $U_X=X/q-(x/q)VV^*$, and similarly
for $U_Y$, to handle products of quotients. The ideal raw derivative
along the curve is bounded by Lemma~\ref{reduction}. The chain rule gives
\[
 \norm{\Psi(\mathfrak m^\circ+\Delta)-\Psi(\mathfrak m^\circ)}_{C^1(z)}
 \le C\big(t^{-1}\norm{\Delta_z}+t^{-2}\norm\Delta\big)
\]
pointwise, with the left side denoting value plus derivative norms.
This costs at most a fixed exponential in $n$. The derivative of physical
energy in the incoming coordinate stays bounded by the entrance bound
times a constant for the finitely many intermediate steps, since full
returns expand. Altogether the one-step errors in scaled coordinates
and their slopes are at most
\begin{equation}\label{scalederror}
         \xi_n=\exp[C_1(n+1)^2]\,\eta_n^{1/4}
\end{equation}
with $C_1$ depending on $K$, the chosen family and the exponential
bounds. On a word of fixed length the accumulated error in the curve
estimates is at most $C\sum_{i=0}^{k-1}\xi_{n+i}$ by the chain rule
and the uniform second derivative bounds. The induction is performed
on the preimages of the slightly extended ideal branches. Each
intermediate image lies inside its prescribed neighbourhood by the
strict margins and the finite-step estimates. No interpolation across
a rejected energy interval is used.

\smallskip
\noindent\emph{Closing the induction.}
We detail how to choose the exponential bounds just used. Choose
$\beta\in(0,1)$ smaller than half the minimum of the ideal $|q'/q|$
on the selected one-step neighbourhoods. Require $\xi_n\le\beta|q_n|$
and that each change to the two bounds~\eqref{lifts} be at most one.
Then
\begin{equation}\label{recursions}
 |q_{n+1}|\ge\beta|q_n|,\quad
 \norm{P_{n+1}}\le C\norm{P_n}+1,\quad
 \norm{R_{n+1}}\le\norm{R_n}+C\norm{P_n}^2/|q_n|+1 .
\end{equation}
Starting with finite bounds at a fixed level and a positive lower bound
on $|q|$, the first two inequalities give exponential bounds and the
last one sums a geometric majorant. Choose these majorants with slack
before imposing the smallness requirements. In estimating the correction
at step $n$ one uses only the old majorants, the ideal lower bound
on $|q'|$ and~\eqref{lifts}. Thus the stated requirements suffice by
induction.

First take the single high branch. Fix a sufficiently late finite
entrance $n_0\ge n_{\rm g}$ in Lemma~\ref{entrance} inside the curve
neighbourhood just constructed. On its compact extended interval the
finitely many previous birth inverses are bounded in the black limit.
For each fixed stage up to $n_0$, $F_j$ converges in $C^1$ to
$E-A_{S_j}$ as $\lambda\to\infty$, uniformly over configurations there.
Indeed the initial white correction is $O(\lambda^{-1})$ and its
derivative $O(\lambda^{-2})$, and the finitely many eliminated
blocks have a uniform black-limit gap. This argument is independent of
the weighted estimates. The open matrix converges to the open black
matrix, and the connector differs in $C^1$ from the tip bond by $o(1)$.
Use~\eqref{dilation} for this initial difference. Since $|q_{n_0}|$
has a positive minimum on the compact entrance, the normalized variables
and slopes converge as well. Thus all entrance bounds can be fixed
uniformly for sufficiently large $\lambda$.

Choose the high-branch exponential majorants from~\eqref{recursions},
then $K$ large enough to cover the earlier tests and
$2A_n\le b_n$ for the entire high iteration. Finally choose
$\Lambda$ such that Lemma~\ref{weight} holds and the estimates
\eqref{eta}, \eqref{scalederror} satisfy all the smallness requirements
for $n\ge n_0$. This is possible because
$\inf_{n\ge n_0}(3/2)^n/(n+1)^2>0$.
It gives arbitrarily many high returns, with the small variables and
slopes tending uniformly to zero and with a fixed reserve in the
neighbourhood of the neutral coordinates.

Now fix $\lambda>\Lambda$ and choose any return family. Keep $K$ and
$\lambda$ unchanged. Continue with the high branch up to level $N$.
For the new family choose $\beta$ also below the previous high value.
The majorants in~\eqref{recursions} may be taken exponential in the
\emph{total} level, independently of $N$, by using the larger of the two
growth factors and the smaller lower multiplier from the start.
Thus the new bound $2A_n\le b_n$ holds for every sufficiently large $n$.
The other requirements, including summability with an arbitrarily small
tail and $\xi_n\le\beta |q_n|$, hold eventually by~\eqref{scalederror}.
Choose $N$ beyond these cutoffs and so late that the incoming high
curve has the required small sizes and slopes. The limiting formulas
on the face are the same everywhere in the fixed neutral neighbourhood.
The remaining drift of $b$ can be made arbitrarily small by this delay.
The construction therefore continues for all words at this one
coupling. This proves both assertions.
\end{proof}
\section{Exact interval masses and narrow spectral islands}\label{sec:counts}

\subsection{Two tests on the coarse graph}
Let $Q_G=\BB_G\BB_G^*=D_G+A_G$ be the signless Laplacian of a black
component $G$, where $D_G$ is its degree matrix. The norm is at most
eight. The nonzero spectra of $Q_G$ and $\BB_G^*\BB_G$ coincide, with
equal multiplicities in finite dimension. For a finite $G$ write
$i_G(z)$ for the number of eigenvalues of $Q_G$ greater than $z$.

\begin{lemma}\label{qcount}
The endpoints of $J$ have uniformly positive distance from the edge
spectra of all coarse components. On a finite component the number
of edge eigenvalues in $J$ is $|H|$ if $G=\Phi^2 H$, and zero if
$G$ has age less than two. In $J_2=[1.99,2.01]$ the only possible
edge eigenvalue is the simple eigenvalue $2$ of a component $P_2$.
The other components have a uniform gap throughout $J_2$.
\end{lemma}
\begin{proof}
In $zI-Q_{\Phi H}$ eliminate the four arms at each old vertex.
An unmatched arm has diagonal $z-1$. A matched pair has diagonal $z-2$
and off-diagonal $-1$. The reduction to centres, for $z\ne1,3$, is
\begin{equation}\label{decim}
             \frac{p(z)I-Q_H}{(z-1)(z-3)} .
\end{equation}
Indeed the part of a centre diagonal independent of its old degree is
$z-4-4/(z-1)$, and each paired arm changes this by
$-1/((z-1)(z-3))$. The same factor with negative sign occurs off the
diagonal on each old edge. For $z>3$ the eliminated block is positive,
so $i_{\Phi H}(z)=i_H(p(z))$.

Let $l=5.30$, $r=5.53$. Then $3<p(l)<5$, $p^2(l)<0$,
$p(r)>5$ and $p^2(r)>8$, with superscripts denoting iteration.
Thus two successive reductions give the asserted difference $|H|$.
For age zero or one use $\spc Q_{P_i}\subset[0,3]$.
For $z\in J_2$ the first reduction is regular, $p(z)>5$ and
$p^2(z)>8$. The same invertibility test, with no inertia comparison
at $z<3$, excludes all inflated components. At birth the spectra are
$\{0\},\{0,2\},\{0,1,3\}$. These tests hold with strict margins,
including in neighbourhoods of the relevant endpoints. The bounded
inverses in~\eqref{decim} work for infinite graphs as well, since each
removed block is a direct sum of the same one- and two-site matrices
and the degrees are bounded.
\end{proof}

\subsection{Inertia per lattice site}
For a bounded covariant operator $T$ on the marked space let
$\tau(T)=\mathbb E\ip{\delta_0}{T\delta_0}$, extending a compression by
zero. This is a trace. Expand a product through the intermediate lattice
site, use stationarity and change that site to its negative. The sums
are absolutely integrable by Cauchy--Schwarz. On any covariant coordinate
set use $\tau_+(T)=\tau(\one_{(0,\infty)}(T))$.
For a norm-continuous path of uniformly invertible self-adjoint matrices
or operators, continuous in the uniform operator norm on the marked
space, this number is constant. Indeed along a sufficiently short piece
the positive projections have distance less than one and hence are
unitarily equivalent by the polar decomposition used in
Lemma~\ref{reduction}. The trace is unchanged. Block triangular
congruences implementing Schur elimination have a path to the identity,
by scaling their off-diagonal blocks. In particular whenever $F_n$
and the removed block are invertible,
\begin{equation}\label{inertia}
  \tau_+(E-H)=\tau_+(E-H_{X_n})+\tau_+(F_n).
\end{equation}
All operator paths used in this formula are uniformly bounded at a
fixed finite stage by the preceding estimates. They are covariant on
the marked space since the chosen single and pair matrices are the
same in all copies.

For a direct sum on finite components we can assign its trace on
each component equally to that component's vertices. This follows by
sending each diagonal entry equally to all vertices of its component
and interchanging sender and receiver by stationarity. The argument
applies to projections by positivity. In particular, in a level-$n$
assembly we may compute the ordinary inertia difference on each finite
coarse component and sum per unit coarse area, multiplying by $9^{-n}$
to recover physical area. Infinite components have zero frequency.
Equivalently one can first restrict this averaging to components with
at most $M$ vertices and then let $M$ increase, since at fixed $n$
the trace contribution per coarse vertex is bounded by $5^n$.

\begin{proposition}\label{mass}
After a sufficiently late start in Proposition~\ref{persist}, every
complete return interval $I_n$ at total level $n$ has its two endpoints
in the resolvent set of the full operator, and
\begin{equation}\label{massformula}
                   \nuL(I_n)=\frac{1}{162\cdot9^n}.
\end{equation}
\end{proposition}
\begin{proof}
Throughout $I_n$, $G_n$ exists and the open matrix is invertible.
By Lemmas~\ref{coarse} and~\ref{qcount}, for both endpoints the full
assembly has inverse norm at most $C^{n+1}$, using~\eqref{growth}.
Its straight-line interpolation with $F_n$ at each endpoint is
invertible by~\eqref{eta}. This proves the gap assertion and permits
using the assembly for the last term of~\eqref{inertia}. The first
term has unchanged inertia throughout $I_n$.

For a finite coarse component compute the change using the two
complements of~\eqref{block}. The open matrices, the involutions and
the nonresonant complements have constant inertia on the interval.
At either endpoint the error inside the parentheses in~\eqref{edgeform}
can be linearly removed by the uniform gap. As $q_n$ has constant
nonzero sign, the change in positive inertia as the energy increases is
\[
 -\operatorname{sgn}(q_n\,\partial_E z_n)\,
     \tr\one_J(\BB_G^*\BB_G).
\]
The sign factor is common to all components. By Lemma~\ref{qcount}
each component $\Phi^2 H$ contributes one unit in absolute value per
vertex of $H$. Assigning these units to their ancestors gives
$(1/2)9^{-2}=1/162$ per unit coarse area. Since $\tau_+(E-H)$ is
nondecreasing and the unsigned count is positive, the sign is positive.
Rescaling by $9^{-n}$ proves~\eqref{massformula}.
\end{proof}

\subsection{A terminal interval at the dimer energy}
Take a long sequence of single high returns and follow it by two steps
with final target $J_2$. In the ideal coordinates the inverse image
$g_2^2(J_2)$ is strictly inside $J$ and $g_2(J_2)\Subset(5,5.30)$.
The two preterminal intervals avoid all the forbidden values and have
nonzero $m$. We give the construction for every sufficiently late
return curve in a fixed family, including the single high branch.
Slightly enlarge $J_2$, preserving these margins and compact containment
of its double inverse image in $J$. In this first preimage chart at
level $n-2$, apply~\eqref{birthbound}--\eqref{scalederror} once to
obtain the next chart. The latter lies outside $J$, but in a compact
regular neighbourhood of $g_2(J_2)$, where the same one-step bounds
apply again. The two additional charts have fixed constants, and the
exponential majorants in~\eqref{growth} absorb two fixed steps.
By uniform convergence in $C^1$ to the two ideal maps along late
curves, the composite is monotone and its image covers $J_2$ with
a margin. Restrict to the exact crossing. No test at the terminal
level is used.
Write $n$ for that total terminal level, $I_n^{(2)}$ for the resulting
interval and use $z_n$ on it. The same inverse bounds as in~\eqref{growth}
hold there. In particular $q_n,\alpha_n$ tend to zero uniformly.

At the two endpoints apply the proof of Proposition~\ref{mass}, now with
the second part of Lemma~\ref{qcount}. Each dimer contributes one
state, and all other components contribute zero. Thus
\[
           \nuL(I_n^{(2)})=1/(54\cdot9^n).
\]
We prove the width estimate without imposing any small-denominator
condition on the terminal dimer. On one actual dimer component $C$
of age $n$ take $D_C(E)=F_n(E)|_C$. Its endpoint inverses have norms
at most $C_0^{n+1}$ and its positive inertia increases by one, by
the same finite-component comparison at both endpoints.
Moreover
\[
          \partial_E D_C(E)
             =\big(I+T_nG_n^2 T_n^*\big)|_C\ \ge\ I.
\]
The ordered eigenvalues are strictly increasing with slope at least
one in the difference quotient sense. Exactly one crosses zero, at
an energy $e_n$. Its absolute value at $E$ is at least $|E-e_n|$.
Every other eigenvalue has modulus at least $C_0^{-n-1}$ by one
of the endpoint estimates. In particular $e_n$ stays away from both
endpoints by at least $\exp[-C_K(n+1)^2]$, using the upper bound
$1+C b_n^2$ on the derivative and increasing $C_K$ if necessary.

By~\eqref{eta}, all other dimer blocks agree with this one up to
$2\eta_n$ after rigid identifications. For the nondimer components
the assembly has inverse norm at most $C_0^{n+1}$ throughout
$I_n^{(2)}$ after increasing $C_0$. Replace every assembled dimer by
$D_C$ and retain the other assembled components. The resulting direct
sum differs from $F_n$ by at most $2\eta_n$. It follows by a Neumann
series that $E-H$ is invertible on $I_n^{(2)}$ when
$|E-e_n|>4\eta_n$, for all sufficiently large $n$. Thus
$B_n=\Sig\cap I_n^{(2)}$ satisfies~\eqref{island}. The bounds allow
internal gaps within $B_n$. All constants here are uniform over
histories of the chosen family. In particular
\begin{equation}\label{isolation}
 \diam B_n\le 8\eta_n,\qquad
 \dist(B_n,\partial I_n^{(2)})\ge
             \exp[-C_K(n+1)^2]-4\eta_n .
\end{equation}

\begin{proof}[Proof of \eqref{renyi}]
Let $\epsilon_n=C\exp[-c(3/2)^n]$ be the upper bound in~\eqref{island}.
For $\epsilon_n\le\epsilon<\epsilon_{n-1}$, one mesh interval carries
at least $1/(108\cdot9^n)$ since $B_n$ meets at most two such intervals.
The quotient in~\eqref{renyi} is between zero and
$t(\log108+n\log9)/((t-1)|\log\epsilon|)$, which tends to zero.
\end{proof}

\begin{corollary}\label{concentration}
Let $\omega_\lambda(r)=\sup_{E\in J_*}\nuL([E-r,E+r])$ and
$\gamma=\log9/\log(3/2)$. For $\lambda>\Lambda$ and all sufficiently
small $r>0$ there are bounds
\[
     c_\lambda(\log(1/r))^{-\gamma}\le \omega_\lambda(r)
       \le C_\lambda(\log(1/r))^{-1},
\]
with positive constants independent of $r$. In particular the
integrated density of states has no uniform positive H\"older
exponent on $J_*$.
\end{corollary}
\begin{proof}
Take $\epsilon_n\le r<\epsilon_{n-1}$ as above. A ball of radius $r$
centred anywhere in $B_n$ contains mass at least $9^{-n}/54$, and
$\log(C/r)>c(3/2)^{n-1}$. This proves the lower bound. The islands
are contained in a fixed closed subinterval of the interior of $J_*$,
so these balls also give the assertion about H\"older exponents.
For the upper bound use the discrete estimate of Bourgain and
Klein~\cite[Theorem 1.2]{BK}. A change of sign of the hopping is
unitary on the square lattice. The normalized finite-volume counting
measures converge weakly to $\nuL$ by the frequency argument in
Section~\ref{sec:geom}, since for any polynomial only a strip of
bounded width sees the boundary. Applying their bound on an enlarged
interval of length $4r$ suffices.
\end{proof}
\section{Hausdorff dimension and local scaling}\label{sec:dim}

\begin{proof}[Proof of \eqref{mainlb}]
Fix $\lambda>\Lambda$. To avoid any reliance on a decimal evaluation
of $d_p$, observe that if $d_p\le0.49$ the claim follows from
Theorem~\ref{multi}, proved independently below. Otherwise, for
$0.49\le s<d_p$ take the words and bounds
of Lemma~\ref{words} and implement them by Proposition~\ref{persist}.
Complete cylinders shrink to points by the uniform expansion and the
initial diffeomorphism. Every infinite address gives a point of
$\Sig\cap J_*$ by Proposition~\ref{mass} and closedness. We give
an independent spectral inclusion argument which does not use the trace.

Fix the limiting physical energy and a marked configuration. At a
return level $n$, choose a dimer in its coarse colouring. On its two
cores set $b=(r,r)/\sqrt2$ in the joined coordinates and
$u=P_I b$ on the cores, with zero extension to $S_n$. Here $P_I$
is the lift in~\eqref{glue} before joining. Then
$(\JJ_I+L_{II})b=\mu b$, so
\[
  \Gamma_I u=\JJ_I b-\mu b,\qquad
  \mathcal A_n(P_2) u=\mu\Gamma_I^*\JJ_I b.
\]
The first identity bounds $\norm u$ below by a fixed positive constant
since $\norm{\Gamma_I}$ is bounded and $\mu=O(q_n)\to0$.
The dimer is an entire coarse component. By~\eqref{eta},
$\norm{F_n u}\le C|q_n|+\eta_n\norm u$. Extend $u$ to $X_n$ by
$G_n T_n^*u$. The extension belongs to $\ell^2$, has norm at least
$\norm u$, and has residual $(F_nu,0)$ in the splitting $S_n,X_n$.
After normalization the residual tends to zero. This proves inclusion
by the approximate eigenvector criterion.

Assign independent letter probabilities $L_w^{-s}/\sum_v L_v^{-s}$
and push this probability forward by the physical coding. Two addresses
first differing after the prefix $w_1\ldots w_j$ have energy separation
at least $c\prod_{l=1}^j L_{w_l}^{-1}$ by pulling back the uniform
separation in the parent coordinate. Stop each address when this product
first drops below $r$, omitting $c$ in the stopping rule.
Every stopped cylinder has probability at most $r^s$ and distinct
stopped cylinders are at least $cr$ apart on the coded set.
An interval of length $r$ has mass at most $C r^s$. Summing over covers
gives the lower bound $s$. Let $s$ increase to $d_p$ at the fixed
coupling, using a possibly different delayed start for each $s$.
Together with Section~\ref{sec:counts} this proves Theorem~\ref{main}.
\end{proof}

\subsection{Comparing the two measures on the same intervals}
Consider a return family of word length $k$ from Proposition~\ref{persist},
starting late enough for Proposition~\ref{mass}.
Let $\sigma$ denote the shift on one-sided sequences of letters from
this family. For a sequence $\omega$ let $\pi(\omega)$ be its ideal
coding by $g_w$ and $E(\omega)$ its physical energy. Define
\[
                 \varphi(\omega)=
              \log|(p^k)'(\pi(\omega))|.
\]
For a Bernoulli probability $\mathbb P$ on the letters let
$h(\mathbb P)$ be its one-letter entropy and
$\chi(\mathbb P)=\int\varphi\,d\mathbb P$.

\begin{proposition}\label{formula}
For $\mathbb P$-almost every address,
\[
 d_{\nuL}(E(\omega))=\frac{k\log9}{\chi(\mathbb P)},\qquad
 d_{E_\#\mathbb P}(E(\omega))=\frac{h(\mathbb P)}{\chi(\mathbb P)} .
\]
Consequently
$\Hd\mathcal E_\lambda(k\log9/\chi(\mathbb P))
\ge h(\mathbb P)/\chi(\mathbb P)$.
\end{proposition}
\begin{proof}
Let $I_j(\omega)$ denote the physical interval after $j$ complete
letters, at total level $N+jk$. Uniformly in addresses,
\begin{align}
 \log |I_j(\omega)| &=-\sum_{i=0}^{j-1}\varphi(\sigma^i\omega)+o(j),
                                                        \label{distort}\\
 \log \dist(E(\omega),\partial I_j(\omega))
                  &=-\sum_{i=0}^{j-1}\varphi(\sigma^i\omega)+o(j).
                                                        \label{margin}
\end{align}
To verify these estimates, every physical inverse letter is a contraction
of ratio at most $\ell_0^{-1}<1$ in the incoming coordinate, and its
distance from the ideal inverse tends to zero uniformly at late levels.
If $\epsilon_i$ is the largest uniform inverse-branch error over
histories after $i$ letters, the coordinate of $E(\omega)$ at level
$N+ik$ differs from $\pi(\sigma^i\omega)$ by at most
$\sum_{l\ge i}\ell_0^{i-l}\epsilon_l$. This tends to zero uniformly
since $\epsilon_i\to0$.
By $C^1$ convergence the corresponding logarithmic derivatives have the
same property. For any other point of $I_j(\omega)$ the coordinate
separation at step $i$ is at most $|J|\ell_0^{-(j-i)}$. Replacing the
physical log derivatives by the ideal ones costs a sum of $o(1)$ errors,
and the variation of the ideal log derivatives costs a geometric sum
by their uniform Lipschitz bound on the finite charts. Thus the total
variation of the log derivative is $o(j)$. The initial diffeomorphism
has bounded log derivative. This proves~\eqref{distort}, and the next
letter places the coded point a uniform distance from both endpoints in
the final coordinate, proving~\eqref{margin}.

By the ergodic theorem the sum in~\eqref{distort} is
$j\chi(\mathbb P)+o(j)$ almost surely. By~\eqref{massformula},
$\log\nuL(I_j)=-(N+jk)\log9-\log162$, while the independent
letter law gives $\log(E_\#\mathbb P)(I_j)=-j h(\mathbb P)+o(j)$
almost surely. For any $0<\delta<\chi(\mathbb P)$ compare a ball of
radius $r$ about the coded point with the cylinders at depths
$\lfloor|\log r|/(\chi+\delta)\rfloor$ and
$\lceil|\log r|/(\chi-\delta)\rceil$. The former contains the ball
and the latter lies inside it for all sufficiently small $r$.
Letting $\delta$ decrease to zero gives the two limits.
For the dimension assertion restrict the pushed probability to a
positive-mass set on which its ball masses are at most $r^s$ below
a common scale, for any $s<h/\chi$. Such a set exists by the second
limit and may be taken inside the level set of the first. The covering
argument proves the claim.
\end{proof}

\subsection{An interval of exponents}
The fixed point of $g_2$ is $4+\sqrt2$ and $p'(4+\sqrt2)=5+8\sqrt2$.
Take as letters the length-thirteen words $2^{13}$ and $22\,1^{11}$,
where superscripts here mean repetitions. Their first two symbols place
the images in the interior of $J$. The first word contracts the two
transverse directions by the high-branch bounds. For the second,
Appendix~\ref{sec:check} bounds the two products by $0.001$ and $0.81$.
Their images are separated and all intermediate charts are regular.
Writing $z_{\rm b}$ for the fixed point of $g_2^2 g_1^{11}$, set
\[
 d_{\rm b}=\frac{13\log9}{\log|(p^{13})'(z_{\rm b})|}.
\]
The bounds in Theorem~\ref{multi} are verified in the appendix.
The pure addresses realize the endpoints by Proposition~\ref{formula}.
The mean $\chi$ varies continuously with the Bernoulli weight because
$\varphi$ is continuous on the compact sequence space. All intermediate
exponents are therefore attained by laws of positive entropy.

\subsection{How much of a moment can one island account for?}
Set $p_j(\epsilon)=\nuL([j\epsilon,(j+1)\epsilon))$ and
$Z_t(\epsilon)=\sum_j p_j(\epsilon)^t$. The two letters above
also distinguish the lower bound used for~\eqref{renyi} from a
claim about the fraction of a moment contributed by a particular island.

\begin{proposition}\label{share}
Fix $t>1$. For all sufficiently small $\epsilon$ choose $n$ by
$8\eta_n\le\epsilon<8\eta_{n-1}$. There are at least $2^m$ disjoint
terminal islands of mass $M_n=1/(54\cdot9^n)$, where
$m=\lfloor (n-N-2)/13\rfloor$ for a fixed $N$. For any one of these
islands the mesh cells meeting it contribute at most
$2^{t-1-m}Z_t(\epsilon)$. In particular
\[
 Z_t(\epsilon)\ge 2^{m+1-t}M_n^t
 \ \ge\ c_{\lambda,t}\,(\log(1/\epsilon))^{-(t\log9-(\log2)/13)/\log(3/2)} .
\]
\end{proposition}
\begin{proof}
Use common samples, embeddings and dilation budgets on the whole
two-letter tree. The letter $2^{13}$ can be taken as thirteen successive
single high branches, by uniqueness on the same monotone crossing.
For each prefix of $m$ letters, append $n-N-2-13m$ single high
steps and then the two steps of Section~\ref{sec:counts} targeting
$J_2$. There are just thirteen possible tail lengths, so the finite
extensions preserve the uniformity in~\eqref{isolation}. The
resulting intervals are disjoint because different prefixes lie in
separated return intervals. This construction includes the sequence
using only the high branch before the terminal steps.

For large $n$, $8\eta_{n-1}$ is smaller than the distance from
each island to its two interval endpoints by~\eqref{isolation}.
At most two cells meet each island. Their union is contained in its
own terminal interval and has mass exactly $M_n$. Its contribution to
$Z_t$ lies between $2^{1-t}M_n^t$ and $M_n^t$ by convexity.
The collections of cells are disjoint, giving both the fraction
estimate and the first lower bound. Finally
$\log(1/\epsilon)\ge c(3/2)^{n-1}$ for large $n$ by~\eqref{eta}.
This proves the second bound.
\end{proof}

This estimate leaves open the possible contribution of cells outside
the chosen collections.

\subsection{A large level set at exponent one}
On the three original symbols consider the laws
\[
     P_-=(28746,43308,27946)/10^5,\qquad
     P_+=(28747,43306,27947)/10^5 .
\]
Use the same notation for their Bernoulli measures on the original
three-symbol space. Let $\pi_0$ be the corresponding inverse-branch
coding, $\chi_\pm=\int\log|p'|\circ\pi_0\,dP_\pm$ and
$h_\pm$ their one-symbol entropies. The finite tests in the appendix give
\begin{equation}\label{lawineq}
 \chi_-<\log9<\chi_+,\qquad
 \min(h_-,h_+)>0.49019\log9,\qquad
 \int\log f_j\circ\pi_0\,dP_\pm<0\quad(j=3,5).
\end{equation}
We explain the passage from these laws to \emph{finite} return families,
since they need not contract transversely on every individual symbol.

Fix $\delta>0$ so small that the intervals of radius $2\delta$ about
$\chi_\pm$ lie strictly on opposite sides of $\log9$, the entropy
inequalities remain strict after subtracting $2\delta$, and the four
negative means remain negative after adding $2\delta$.
For every sufficiently large $k$, take length-$k$ prefixes starting
with $22$ of sequences whose three empirical means in~\eqref{lawineq}
are within $\delta$ of the respective expectations and whose prefix
probabilities are at most $\exp[-k(h_\pm-\delta)]$.
The ergodic theorem and the law of large numbers show that these
prefixes have total probability bounded below, since the event of
starting with $22$ has a fixed positive probability.
There are at least $\exp[k(h_\pm-2\delta)]$ such words in each group.

By the oscillation bound in Section~\ref{sec:dyn} the estimates on the
means hold with tolerance $2\delta$ throughout the corresponding
cylinders on $D$. In particular the two groups are disjoint and, by
\eqref{tele}, both transverse products on returns to $J$ are less
than $1/4$ for large $k$. Their union is a return family.
Give the first group total probability $b$ and the second $1-b$, with
uniform probabilities within each group. Its mean per word divided by
$k$ passes through $\log9$ as $b$ ranges from zero to one.
At an equality the entropy per word is at least
$k\min(h_--2\delta,h_+-2\delta)$. Proposition~\ref{formula} proves
$\Hd\mathcal E_\lambda(1)\ge0.49019$, completing Theorem~\ref{multi}.

\begin{remark}
The measure used in the proof of~\eqref{mainlb} distributes mass only
on selected branches. The physical density of states assigns mass to
all branches, including the islands in~\eqref{island}. In particular
\eqref{renyi} places no upper bound on the dimension in~\eqref{mainlb}.
\end{remark}
\appendix
\section{Finite inequalities and their verification}\label{sec:check}

All finite checks use closed rational intervals. We include the algorithms
and the rounding rules so that the constants can be checked independently
of the supplementary implementation. One run of \texttt{python verify.py}
performs all tests. None of the tests uses eigenvalue computations or a
sample of the infinite-volume spectrum.

\subsection{Entrance and high branch}
For these tests round every elementary interval operation outwards to
multiples of $10^{-42}$. Use endpoint addition, the four products for
multiplication, and for reciprocals use the reversed endpoints after
excluding zero. Differentiate the same expressions by pair arithmetic
$(u,\dot u)$, using the product rule and
$(1/u)^{\boldsymbol{\cdot}}=-\dot u/u^2$.

Divide $J_*$ into 256 equal closed intervals. Start on each with
$(E,\dot E)=(E,1)$ and the age-one formulas of Section~\ref{sec:dyn}.
In each of four updates form $D_d$ for $d=0,1,-1,3$, checking
$0\notin D_d$ in each case. Form $v=D_{-1}D_3$ and evaluate
\[
 z'=-2\big(a-(-1+q(a-1))/D_{-1}\big)v,\qquad q'=q/v.
\]
At the end the lower bound for $\dot z$ exceeds $20000$,
$-3/1000<q<0$ and $|\dot q/\dot z|<1/100$. The separate evaluations
at the left and right endpoints give $z<5.30$ and $z>5.53$,
respectively. For the high branch use the Cartesian product of
48 equal intervals in $[5.365,5.465]$ and 12 in $[-0.003,0.003]$,
with $\dot z=1$ and $\dot q\in[-0.01,0.01]$ in every box.
The same four denominator tests hold and
\[
           \dot z'>10,\qquad |1/v|<0.8,\qquad
                |\dot q'/\dot z'|<0.01 .
\]
With each of the 12 input $q$ intervals, point evaluation at the
two $z$ endpoints again bounds the left image below $5.30$ and the
right image above $5.53$.

\subsection{Branch enclosures}
Use the grid of mesh $10^{-18}$. For a rational grid point $y$ enclose
each $g_i(y)$ by bisection of $p(x)-y$ on its indicated monotonicity
bracket, returning either an exact grid root or the two enclosing
grid neighbours. Apply this to the endpoints of an interval, reversing
their order on the middle branch. On a resulting enclosure $[a,b]$
bound $|p'|$ using the endpoints and $8/3$ if present. The lower bound
on the three first images exceeds four. For each $f_j$ use the larger
of the two endpoint values, since there is no pole in these intervals.
This procedure also verifies $g_2^2(D)\Subset J$ and
$g_2(J_2)\Subset (5,5.30)$.

\subsection{The two transfer tests}
Divide $D$ into 140 equal closed intervals $I_i$. For each $I_i$ and
branch $g_l$ enclose $g_l(I_i)$ by $A_{il}$ as above. Let
$d_{il}$ be the resulting lower bound on $|p'|$ and $b_{il}$ the upper
bound on $f_j$. Put $S=10^{10}$ and let $w_{il}$ be the least
nonnegative integer satisfying
\[
          w_{il}^{100}\,d_{il}^{49}\ \ge\ S^{100} b_{il}^{100t}.
\]
Here $100t$ equals 30 or 13. With $v_i^{(0)}=1$, the iteration
including cells that touch at an endpoint is
\[
  v_i^{(r+1)}=\sum_{l=0}^{2}w_{il}
             \max\{v_a^{(r)}:I_a\cap A_{il}\ne\varnothing\}.
\]
By induction $S^{-r}v_i^{(r)}$ majorizes
$\mathcal L_{j,t}^r\one$ on $I_i$. The two integers
$\lceil 10^6 S^{-64}\max_i v_i^{(64)}\rceil$ are $2091$ for $j=3$
and $464915$ for $j=5$, proving~\eqref{press}.

\subsection{Logarithms, typical words and the periodic point}
All expectations in this step use rational probabilities. To enclose
$\log x$, write $x=2^l u$ with $1\le u<2$, and apply the formula below
both to $u$ and to $2$. Let $y=(u-1)/(u+1)$, so $0\le y\le1/3$.
Then
\[
  0\le\log u-2\sum_{i=0}^{25}\frac{y^{2i+1}}{2i+1}
             \le\frac{18}{8\cdot53\cdot 3^{53}}.
\]
One can round the powers and terms outwards on the $10^{-25}$ grid,
multiplying by the exact $y^2$ to pass to the next power. The log of
nine is between $2.19722457$ and $2.19722458$.

Enclose all $3^7$ intervals $g_w(D)$ by backward iteration. Multiply
each bound on a logarithm by the corresponding product probability
and sum. The following endpoints are rounded outwards.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Law & Lower $\chi$ & Upper $\chi$ & Upper mean $\log f_3$
    & Upper mean $\log f_5$\\
\midrule
$P_-$ & $2.1972182$ & $2.1972194$ & $-0.6739033$ & $-0.2739867$\\
$P_+$ & $2.1972311$ & $2.1972323$ & $-0.6738679$ & $-0.2740183$\\
\bottomrule
\end{tabular}
\end{center}
For each probability vector the sum $-\sum_i P_i\log P_i$ exceeds
$0.49019$ times the upper bound on $\log9$ when one uses the unrounded
intervals from the series.

Finally, for $w=22\,1^{11}$ start at $J$ and apply its symbols in
reverse order. The final interval lies in $(5.402,5.403)$.
The product of the 13 upper bounds for $f_3$, multiplied by $553/530$,
is below $0.001$. The product for $f_5$ is below $0.81$.
Apply the word twice more to enclose the fixed point and use one
further application to bound the product of $|p'|$ at the 13 orbit
positions. The same logarithm intervals give
$1.1208268<13\log9/\log|(p^{13})'(z_{\rm b})|<1.1208269$.

\end{document}